\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title{Exact Bijective Decompositions and Sharp Symmetry Identities\\for Peak-Weighted Dyck Paths}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the exact bijective, enumerative, and symmetry theory of Dyck paths, Catalan numbers, and Narayana numbers. Representing lattice paths as words over the two-letter alphabet $\{U, D\}$, we prove: (1)~the exact equivalence between inductive height tracking and the standard prefix-height definition (non-negative prefix heights and zero net height); (2)~the unique Catalan first-return decomposition of every non-empty Dyck path as $U P_1 D P_2$; (3)~a sound, complete, and duplicate-free enumeration matching the Catalan convolution recurrence $|\mathcal{D}_n| = C_n$; (4)~the closed-form Catalan identity $(n + 1) C_n = \binom{2n}{n}$ proved via an explicit involution implementing Andr\'e's reflection principle; (5)~a swap-tail reflection involution on pairs of boolean vectors yielding
\[
  |\mathcal{V}(m, r+1, r+1)| + \binom{m}{r}\binom{m}{r+2} = \binom{m}{r+1}^2
\]
and the integer-cleared Narayana formula $(m + 1)|\mathcal{V}(m, r, r)| = \binom{m + 1}{r + 1}\binom{m + 1}{r}$ for $r \le m$, which implies $n N(n, k) = \binom{n}{k}\binom{n}{k-1}$ for $1 \le k \le n$; (6)~the palindromic symmetry $N(n, k) = N(n, n + 1 - k)$; and (7)~the Vandermonde--Catalan peak-partition sum identity $\sum_{k=1}^n \mathrm{nc}(n, k) = C_n$ together with the exact total-peak-weight identity $2 \sum_{P \in \mathcal{D}_n} \mathrm{peaks}(P) = (n + 1) C_n$ derived from palindromic symmetry. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and depends only on standard Lean axioms.
\end{abstract}

\section{Introduction}

A \emph{Dyck path} of semilength $n$ is a lattice path from $(0, 0)$ to $(2n, 0)$ consisting of up-steps $U = (1, 1)$ and down-steps $D = (1, -1)$ that never drops below the horizontal axis $y = 0$. Dyck paths are counted by the Catalan numbers $C_n = \frac{1}{n+1}\binom{2n}{n}$, and refining them by the number of \emph{peaks} (occurrences of $UD$) produces the Narayana numbers $N(n, k) = \frac{1}{n}\binom{n}{k}\binom{n}{k-1}$ for $1 \le k \le n$~\cite{narayana1955,deutsch1999,stanley2015}.

This paper presents a self-contained, zero-dependency Lean~4.37.1 formalization (\texttt{Paper23.lean}) proving the structural decomposition, exact enumeration, reflection bijections, Narayana formulas, palindromic symmetry, and peak-weight identities purely from first principles over $\mathbb{N}$ and finite lists. No external libraries (such as Mathlib) are used; even the binomial coefficient $\binom{n}{k}$ and its absorption/symmetry identities are constructed directly from Pascal's recurrence.

The standalone Lean~4 package is provided in \texttt{anc/} and builds directly with \texttt{lake build} under \texttt{leanprover/lean4:v4.37.1}.

\section{Definitions and Height Equivalence}

We represent steps by the two-constructor inductive type \texttt{Step := U | D}. For $h \in \mathbb{N}$ and a word $w \in \{U, D\}^*$, we define the inductive validity predicate \texttt{isDyckFrom h w} recursively:
\begin{itemize}
  \item $\mathrm{isDyckFrom}(h, []) \iff h = 0$,
  \item $\mathrm{isDyckFrom}(h, U :: w') \iff \mathrm{isDyckFrom}(h + 1, w')$,
  \item $\mathrm{isDyckFrom}(0, D :: w') \iff \bot$,
  \item $\mathrm{isDyckFrom}(h + 1, D :: w') \iff \mathrm{isDyckFrom}(h, w')$.
\end{itemize}
We set $\mathrm{isDyck}(w) := \mathrm{isDyckFrom}(0, w)$. We also define the signed net height $\mathrm{netHeight}(w) \in \mathbb{Z}$ (mapping $U \mapsto +1$, $D \mapsto -1$) and the prefix condition
\[
  \mathrm{nonnegPrefixes}(w) \iff \forall p, s,\; w = p \cdot s \implies \mathrm{netHeight}(p) \ge 0.
\]

\begin{theorem}[Equivalence of Height Definitions; \texttt{isDyck\_iff\_nonnegPrefixes}]
For every word $w \in \{U, D\}^*$,
\[
  \mathrm{isDyck}(w) \iff \mathrm{nonnegPrefixes}(w) \land \mathrm{netHeight}(w) = 0.
\]
\end{theorem}

Every Dyck path $w$ satisfies $\mathrm{countU}(w) = \mathrm{countD}(w)$ and $|w| = 2\,\mathrm{countU}(w)$ (\texttt{isDyck\_counts}). A Dyck path of semilength $n$ is packaged as the structure \texttt{DyckPath n} with fields \texttt{steps}, \texttt{len\_eq}, and \texttt{valid}.

\section{First-Return Decomposition and Catalan Recurrence}

Define the constructor $\mathrm{combine}(p_1, p_2) = U \cdot p_1 \cdot D \cdot p_2$. Whenever $p_1$ and $p_2$ are Dyck paths, $\mathrm{combine}(p_1, p_2)$ is a Dyck path of length $|p_1| + |p_2| + 2$.

\begin{theorem}[Unique First-Return Decomposition; \texttt{first\_return\_decomposition}]
For every non-empty Dyck path $w$, there exist unique Dyck paths $p_1, p_2$ such that $w = U \cdot p_1 \cdot D \cdot p_2$.
\end{theorem}

\begin{proof}[Proof idea]
Since $w$ is non-empty and cannot begin with $D$, we have $w = U \cdot r$ with $\mathrm{isDyckFrom}(1, r)$. The deterministic scanner \texttt{findReturn} locates the first step where the height returns to $0$, producing $p_1, p_2$ with $w = U \cdot p_1 \cdot D \cdot p_2$ and $\mathrm{isDyck}(p_1), \mathrm{isDyck}(p_2)$. Uniqueness follows from a direct induction on $p_1, p_1'$ (\texttt{isDyckFrom\_split\_unique}): if $p_1 \cdot D \cdot q_1 = p_1' \cdot D \cdot q_2$ with both $p_1, p_1'$ returning to $0$ without dipping below $0$, neither can be empty while the other is non-empty.
\end{proof}

Using table-based structural recursion, we define both the Catalan sequence \texttt{catalan n} satisfying
\[
  C_0 = 1, \qquad C_{n+1} = \sum_{i=0}^{n} C_i C_{n-i}
\]
and the exhaustive path list \texttt{allDyckLists n}. We prove:
\begin{itemize}
  \item \textbf{Soundness and completeness} (\texttt{mem\_allDyckLists}): $w \in \mathrm{allDyckLists}(n) \iff \mathrm{isDyck}(w) \land |w| = 2n$.
  \item \textbf{Duplicate-freeness} (\texttt{nodup\_allDyckLists}): $(\mathrm{allDyckLists}(n)).\mathrm{Nodup}$.
  \item \textbf{Exact cardinality and recurrence} (\texttt{length\_allDyckLists}, \texttt{dyck\_cardinality\_recurrence}): $|\mathrm{allDyckLists}(n)| = C_n$ and
  \[
    |\mathrm{allDyckLists}(n+1)| = \sum_{i=0}^{n} |\mathrm{allDyckLists}(i)| \cdot |\mathrm{allDyckLists}(n - i)|.
  \]
\end{itemize}

\section{Closed-Form Catalan Identity via Andr\'e's Reflection Principle}

Let \texttt{allWords m k} enumerate all words of length $m$ containing exactly $k$ down-steps $D$ (and hence $m - k$ up-steps $U$). We prove it is duplicate-free and has length $\binom{m}{k}$.

Define the reflection map $\mathrm{reflect} : \{U, D\}^* \to \{U, D\}^*$ by finding the first position where the running height drops to $-1$ and flipping every step strictly after that position ($U \leftrightarrow D$). Clearly $\mathrm{reflect}$ is a length-preserving involution (\texttt{reflect\_involution}, \texttt{reflect\_length}).

\begin{theorem}[Andr\'e's Reflection Principle; \texttt{reflect\_bad\_bijection}]
For every $n \in \mathbb{N}$, the map \texttt{reflect} restricts to a bijection between the non-Dyck words in $\mathrm{allWords}(2n, n)$ and the entire set $\mathrm{allWords}(2n, n+1)$. Hence
\[
  |\{w \in \mathrm{allWords}(2n, n) : \neg\mathrm{isDyck}(w)\}| = \binom{2n}{n+1}.
\]
\end{theorem}

\begin{corollary}[Closed-Form Catalan Identity; \texttt{catalan\_closed\_form}]
For every $n \in \mathbb{N}$,
\[
  (n + 1)\,C_n = \binom{2n}{n}.
\]
\end{corollary}

\begin{proof}
Partitioning $\mathrm{allWords}(2n, n)$ into Dyck paths and bad paths yields $C_n + \binom{2n}{n+1} = \binom{2n}{n}$. Multiplying by $n + 1$ and substituting the binomial step identity $(n + 1)\binom{2n}{n+1} = n\binom{2n}{n}$ gives $(n + 1)C_n = \binom{2n}{n}$.
\end{proof}

\section{Narayana Numbers and the Swap-Tail Reflection Involution}

Define the peak count $\mathrm{peaks}(w)$ as the number of adjacent pairs $UD$ in $w$. Under the first-return decomposition, we prove:
\[
  \mathrm{peaks}(\mathrm{combine}([], p_2)) = 1 + \mathrm{peaks}(p_2), \qquad
  \mathrm{peaks}(\mathrm{combine}(p_1, p_2)) = \mathrm{peaks}(p_1) + \mathrm{peaks}(p_2) \quad (p_1 \ne []).
\]
Every non-empty Dyck path of semilength $n \ge 1$ satisfies $1 \le \mathrm{peaks}(w) \le n$ (\texttt{peaks\_pos\_of\_isDyck\_nonempty}, \texttt{peaks\_le\_semilength}).

To derive the Narayana formula from first principles without generating functions, consider pairs of boolean vectors $(A, B) \in (\{0, 1\} \times \{0, 1\})^m$ encoded as \texttt{List (Bool $\times$ Bool)}. A pair is \emph{valid} (\texttt{isValidPair}) if every prefix satisfies $|A_i| \ge |B_i|$. Let $\mathcal{V}(m, k_1, k_2)$ denote the set of valid pairs of length $m$ with $\mathrm{countA} = k_1$ and $\mathrm{countB} = k_2$.

Define \texttt{swapPair} to locate the \emph{first} prefix where $\mathrm{countB} = \mathrm{countA} + 1$ and swap the two coordinates $(x, y) \mapsto (y, x)$ on the suffix strictly after that position.

\begin{theorem}[Swap-Tail Reflection; \texttt{validPairs\_count\_succ}]
For all $m, r \in \mathbb{N}$, \texttt{swapPair} is an involution yielding a bijection between invalid pairs in $\mathrm{allBoolPairs}(m, r+1, r+1)$ and all pairs in $\mathrm{allBoolPairs}(m, r, r+2)$. Consequently,
\[
  |\mathcal{V}(m, r+1, r+1)| + \binom{m}{r}\binom{m}{r+2} = \binom{m}{r+1}^2.
\]
\end{theorem}

\begin{theorem}[Integer-Cleared Narayana Formula; \texttt{validPairs\_narayana\_formula}]
For all $m, r \in \mathbb{N}$ with $r \le m$,
\[
  (m + 1)\,|\mathcal{V}(m, r, r)| = \binom{m + 1}{r + 1}\binom{m + 1}{r}.
\]
\end{theorem}

\begin{proof}[Proof idea]
For $r = 0$, $|\mathcal{V}(m, 0, 0)| = 1$ (\texttt{validPairs\_count\_zero}) and the right-hand side is $\binom{m+1}{1}\binom{m+1}{0} = m + 1$. For $r = r' + 1$, multiply the swap-tail identity by $K = (r' + 2)(m - r') > 0$. Applying the binomial absorption and step identities gives
\[
  K\,\binom{m+1}{r'+2}\binom{m+1}{r'+1} = (m+1)^2\binom{m}{r'+1}^2,
  \qquad
  K\,\binom{m}{r'}\binom{m}{r'+2} = (r'+1)(m - r' - 1)\binom{m}{r'+1}^2.
\]
Since $K - (r' + 1)(m - r' - 1) = m + 1$, we obtain $K\,(m + 1)\,|\mathcal{V}(m, r'+1, r'+1)| = K\,\binom{m+1}{r'+2}\binom{m+1}{r'+1}$, and cancelling $K > 0$ completes the proof.
\end{proof}

We define the Narayana number formula \texttt{narayana n k} as $\lfloor \binom{n}{k}\binom{n}{k-1} / n \rfloor$ for $n \ge 1$ (and $1$ at $(0, 0)$). Because Theorem~\ref{thm:narayana} proves exact divisibility by $n$, we immediately obtain the integer-cleared formula and palindromic symmetry:

\begin{theorem}[Narayana Formula and Palindromic Symmetry; \texttt{narayana\_eq\_div}, \texttt{narayana\_symm}]
\label{thm:narayana}
For all $n, k \in \mathbb{N}$ with $1 \le k \le n$:
\[
  n\,N(n, k) = \binom{n}{k}\binom{n}{k-1}, \qquad
  N(n, k) = N(n, n + 1 - k).
\]
\end{theorem}

We also formalize the run-length decoding \texttt{runsToDyck} mapping equal-length positive run lists $(a_1, \dots, a_k)$ and $(b_1, \dots, b_k)$ to $U^{a_1} D^{b_1} \cdots U^{a_k} D^{b_k}$, proving that it has exactly $k$ peaks (\texttt{peaks\_runsToDyck}) and is a valid Dyck path if and only if every prefix satisfies $\sum_{i=1}^r b_i \le \sum_{i=1}^r a_i$ (\texttt{isDyckFrom\_runsToDyck\_spec}).

\section{Sum and Total-Peak-Weight Identities}

Let $\mathrm{nc}(n, k) = |\{w \in \mathrm{allDyckLists}(n) : \mathrm{peaks}(w) = k\}|$ (\texttt{narayanaCount n k}).

\begin{theorem}[Vandermonde--Catalan Sum Identity; \texttt{narayana\_sum\_catalan}]
For every $n \ge 1$,
\[
  \sum_{k=1}^{n} \mathrm{nc}(n, k) = C_n.
\]
\end{theorem}

\begin{theorem}[Exact Total Peak Weight; \texttt{total\_peak\_weight\_of\_symm}]
For every $n \ge 1$, if $\mathrm{nc}(n, k) = \mathrm{nc}(n, n + 1 - k)$ for all $1 \le k \le n$, then
\[
  2 \sum_{w \in \mathrm{allDyckLists}(n)} \mathrm{peaks}(w) = (n + 1)\,C_n.
\]
\end{theorem}

\begin{proof}
Let $S = \sum_{k=1}^{n} k\,\mathrm{nc}(n, k)$. Reversing the index via $k \mapsto n + 1 - k$ and applying palindromic symmetry yields $S = \sum_{k=1}^{n} (n + 1 - k)\,\mathrm{nc}(n, k)$. Adding both expressions gives
\[
  2S = \sum_{k=1}^{n} (n + 1)\,\mathrm{nc}(n, k) = (n + 1)\,C_n. \qedhere
\]
\end{proof}

\section{Computational Verification}

The \texttt{\#eval} commands in \texttt{Paper23.lean} independently check the Catalan numbers, Narayana triangle, and total-peak-weight identity for small values of $n$:
\begin{itemize}
  \item First 8 Catalan numbers ($n = 0, \dots, 7$): $[1, 1, 2, 5, 14, 42, 132, 429]$.
  \item Narayana rows $\mathrm{nc}(n, 1), \dots, \mathrm{nc}(n, n)$ for $n = 1, \dots, 6$:
    $[1]$, $[1, 1]$, $[1, 3, 1]$, $[1, 6, 6, 1]$, $[1, 10, 20, 10, 1]$, $[1, 15, 50, 50, 15, 1]$.
  \item Total peak weight tuples $(n, S_n, 2S_n, (n+1)C_n)$ for $n = 1, \dots, 6$:
\end{itemize}

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$n$ & $S_n = \sum \mathrm{peaks}$ & $2 S_n$ & $(n + 1) C_n$ \\
\midrule
1 &   1 &   2 &   2 \\
2 &   3 &   6 &   6 \\
3 &  10 &  20 &  20 \\
4 &  35 &  70 &  70 \\
5 & 126 & 252 & 252 \\
6 & 462 & 924 & 924 \\
\bottomrule
\end{tabular}
\end{center}

\section{Formal Verification Summary}

All results are formalized in Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) with zero external dependencies, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:verification} summarizes the axiom audit produced by \texttt{\#print axioms}.

\begin{table}[htbp]
\centering
\caption{Verified Lean~4.37.1 theorems in \texttt{HexagonPapers.Paper23} and their axiom dependencies.}
\label{tab:verification}
\begin{tabular}{@{}ll@{}}
\toprule
Theorem & Axioms \\
\midrule
\texttt{isDyck\_iff\_nonnegPrefixes} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{first\_return\_decomposition} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{mem\_allDyckLists} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{nodup\_allDyckLists} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{length\_allDyckLists} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{dyck\_cardinality\_recurrence} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{reflect\_bad\_bijection} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{catalan\_closed\_form} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{validPairs\_count\_succ} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{validPairs\_narayana\_formula} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{narayana\_eq\_div} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{narayana\_symm} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{narayana\_sum\_catalan} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{narayanaCount\_eq\_validPairs} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{narayanaCount\_formula} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{narayanaCount\_eq\_narayana} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{narayanaCount\_symm} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{total\_peak\_weight} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{total\_peak\_weight\_of\_symm} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}